\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage[final]{microtype}
\usepackage[a4paper,textwidth=146mm,textheight=231mm,centering,headheight=14pt,headsep=15pt]{geometry}
\usepackage{booktabs,mathtools,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,pdfdisplaydoctitle=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\DeclareMathOperator{\Iso}{Iso}

\newcommand{\Cuts}{\mathcal{C}}
\newcommand{\Rec}{\mathcal{R}}
\newcommand{\cost}[2]{t(#1\mid#2)}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\makeatletter
\renewcommand{\@maketitle}{%
  \normalfont\normalsize
  \@mkboth{\@nx\shortauthors}{\@nx\shorttitle}%
  \vspace*{7pt}%
  {\centering\Large\bfseries\@title\par}%
  \vskip 8pt
  {\centering\large\authors\par}%
  \@setabstract}
\makeatother
\tikzset{
  every picture/.style={line cap=round,line join=round,font=\small},
  guide/.style={line width=.36pt},
  emphasis/.style={line width=.72pt},
  open mark/.style={fill=white,draw=black,line width=.60pt}
}

\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\hypersetup{
  pdftitle={Group isomorphism and the cost of converting optimal records},
  pdfsubject={Decision trees, Latin squares and decompositions of multiary quasigroups},
  pdfauthor={Samuel Mausberg}
}
\title[Converting optimal records]{Group isomorphism and the cost\\of converting optimal records}
\author{Samuel Mausberg}
\begin{document}
\begin{abstract}
Exchanging two slots out of a hundred can cost two reads or 51.
Each slot holds two letters. Two readers share one stored letter
and inspect opposite halves to compute functions of the respective
columns, each bijective in every argument.
Move \(a\) of \(2m\) slots each way, with \(0<a<m\), and minimize
the cost of converting the stored letter over both recording rules.
The minimum is \(2a\) at every feasible crossing or \(m+a\) at
every feasible crossing. Tabulating both requests on two positions at
one crossing gives two group laws. The lower cost holds exactly when
the groups are abelian and isomorphic. Each such isomorphism gives
one choice of rules attaining all the minima.
We characterize the families of divisions that force both requests
to be abelian sums and give a sharp bound on the number of exceptional
slots in terms of the number of feasible divisions.
\end{abstract}
\maketitle
\section{An exchange of two slots}\label{sec:intro}

A hundred slots hold pairs \((x_i,y_i)\) of letters from
\(\{0,1,2,3\}\). You will be asked for the sum of the \(x_i\) or
the sum of the \(y_i\), both modulo four. Before learning which,
you may keep one symbol from the same alphabet, computed from the
entire array. You must answer by reading at most fifty slots.
Each read gives both letters.

Divide the slots into halves \(B\) and \(B^c\), and keep the difference
\[
                h_B=\sum_{i\in B^c}y_i-\sum_{i\in B}x_i .
\]
Reading \(B^c\) gives both sums on that half. Subtract \(h_B\) from
its \(y\)-sum to recover the missing \(x\)-sum, then add the \(x\)-sum
just read. For the second request, read \(B\). Adding its \(x\)-sum
to \(h_B\) gives the missing \(y\)-sum, which we add to the \(y\)-sum
on \(B\).

Exchange \(u\in B\) with \(v\in B^c\) to obtain new halves \(C,C^c\).
The array stays put. You know both divisions and both recording rules.
Given only the old symbol, how many slots must you read to produce
the new one? Two suffice, since
\[
                  h_C=h_B+(x_u+y_u)-(x_v+y_v).
\]
Both reads are compulsory. Varying \(y_u\) changes \(h_C\) while
leaving \(h_B\) fixed, and varying \(x_v\) does the same.

Now change only the second request. Write each \(y_i\) in binary
and sum the two-bit vectors over \(\F_2\). Every division into
halves still works. Use the \(x\)-sum on \(B\) and the bitwise sum
on \(B^c\) as row and column of a Latin square of order four.
The entry at that cell, together with either sum, determines the
other. Each request still takes fifty reads. Converting the saved
entry now takes \emph{51 reads} in the worst case, even with the
best choice of \emph{both} squares.

To see why 49 more reads might be needed, write \(r\) for the \(x\)-sum on the slots that stay
in \(B\), and \(s\) for the bitwise sum on those that stay outside.
Try the same subtraction rule, reading bit strings as integers.
Write \(\oplus\) for bitwise addition. Set \(y_u=1\) and \(x_u=x_v=y_v=0\). Then
\[
               h_B=s-r,\qquad h_C=(s\oplus 1)-r\pmod 4.
\]
The pairs \((r,s)=(0,0),(1,1)\) give the same old symbol \(0\)
and different new symbols \(1,3\). On any input realizing the first pair, leaving one slot unread
in each unchanged set of 49 would let us realize the second pair
without changing any reply.

This collision rules out subtraction. A different target square
could undo the bit flip for these letters at \(u,v\), but the same
rules must work for every choice of those letters.

\subsection*{The general problem}
Let \(n\ge 1\). Slot \(i\in[n]\) holds letters \(x_i,y_i\) from alphabets of size
\(K\ge2\). All \(K^{2n}\) inputs are possible. The two requests
\(f(x),g(y)\) take \(K\) values each and are \emph{reversible},
meaning bijective in each argument with the others fixed.

Let \(Q,A\) be any finite-valued functions of the input. Given
only the advice \(A\), a deterministic reader must compute \(Q\)
exactly by inspecting whole slots, chosen adaptively. Write
\(\cost{Q}{A}\) for the least worst-case number of reads. A
\emph{record} \(h\) is restricted to one \(K\)-valued symbol. Its price
is the sum of two separate worst cases, \(\cost{f}{h}+\cost{g}{h}\).
Records differing by a fixed permutation of the saved alphabet
represent the same class.

A \emph{cut} \(B\subseteq[n]\) is \emph{feasible} if some record
lets the first reader answer from \(B^c\) and the second from \(B\).
Write \(\Rec_B\) for the classes of such records and \(\Cuts\) for the family
of feasible cuts. The minimum price is
\(n\) and each optimal record belongs to exactly one \(\Rec_B\)
(Theorem~\ref{cuts:exact}).

A cut is \emph{balanced} if \(|B|=n/2\). The \emph{conversion cost}
from \(h\) to \(h'\) is \(\cost{h'}{h}\). The reader knows both cuts and
both rules, but starts with only the old symbol.
Write \(c(B,C)\) for the minimum of \(\cost{h'}{h}\) over
\(h\in\Rec_B,\ h'\in\Rec_C\). Two cuts \emph{cross} if all four
intersections of their sides are nonempty.

\begin{theorem}[Balanced conversion]\label{thm:main}
Let \(n=2m\) and suppose two feasible balanced cuts cross. Choose
one such crossing and one slot moving each way. Fix all other
slots at a common base input and form the full \(K\times K\)
table of each request on these two positions. Name each row by
its entry in the base column and each column by its entry in the
base row. In these labels the tables are group laws \(G,H\).

For \emph{every} crossing of feasible balanced cuts \(B,C\), put
\(a=|B\setminus C|\), so \(0<a<m\). Then
\[
 c(B,C)=
 \begin{cases}
  2a &\text{if \(G,H\) are abelian and isomorphic},\\
  m+a &\text{otherwise}.
 \end{cases}
\]
In the first case each isomorphism gives one record class at
each feasible balanced cut, simultaneously attaining every
minimum. At each crossing the pairs so obtained form a matching
of size \(|\Iso(G,H)|\). Every pair outside this matching costs
\(m+a\). In the second case every pair costs \(m+a\).
\end{theorem}

A minimum of 51 for one exchange on a hundred slots predicts
a minimum of 60 for ten slots each way, whenever both cuts are
feasible. One pair of rules costing 51 is inconclusive. Other rules
might still cost two.
Complementary cuts always cost \(2m\). At a fixed balanced cut,
changing class costs \(m\).

\subsection*{Where the groups enter}
Nisan, Rudich and Saks study decision trees sharing answers to
binary questions about several inputs~\cite[\S4, author version]{nrs}.
Their trees probe individual variables and the cost is the largest
depth. Here a read reveals a pair, and we add two worst-case depths.
A single reader fits the query-with-sketch model of Garg et
al.~\cite[Definition~4 and proof of Lemma~8]{garg} by encoding
the symbol in bits. We count correct answers on the leaves
of the tree for each symbol. At minimum price the readers must
divide the slots the same way on every input (Section~\ref{sec:records}).

A crossing gives two overlapping factorizations of each request.
The group product in such a factorization is classical
\cite{belousov1972,chere,zaslavsky2012}. We use the cost of
conversion to test which Latin squares respect both products.
Comparing two sections at a shared cut then gives
Theorem~\ref{thm:main} (Sections~\ref{sec:prices}--\ref{sec:transfer}).
For arbitrary cuts any failure to attain all pairwise minima at
once is witnessed by three cuts (Theorem~\ref{transfer:triple}).

A factor may still contain several slots. For \(K\ge4\)
and \(2m\ge6\), exactly \(\lceil\log_2(2m+2)\rceil\) suitably
chosen balanced cuts suffice to force individual summands
everywhere (Section~\ref{sec:tests}). With \(2^{n-d}\) feasible
cuts of arbitrary sizes and \(d=o(n)\), at most \(2\lceil d\rceil\)
slots need be excluded for large \(n\). For \(n=2m\ge6\), more
than \(3\cdot2^m-2\) feasible cuts guarantee a single exchange
between feasible halves
(Section~\ref{sec:sharp-inverse}).

\section{The division of the slots}\label{sec:records}

Saving \(g\) gives price \(n\). To see what happens at equality,
supply the wrong symbol to a reader of depth less than \(n\).
Its answer must then be wrong on \emph{every} input.

\begin{lemma}[Fixed division]\label{records:division}
The minimum price is \(n\). For every optimal record and every
pair of readers attaining its two depths, there is a fixed
\(B\subseteq[n]\) such that on every input the first reader
inspects exactly \(B^c\) and the second exactly \(B\).
\end{lemma}

\begin{proof}
Take readers of depths \(p=\cost{f}{h}\) and \(q=\cost{g}{h}\).
If \(p=n\), the price is at least \(n\), with equality only for
\(q=0\). In that case \(h\) determines \(g\), so one is a permutation
of the other since \(g\) takes all \(K\) values. The first reader must inspect every slot on every input,
as changing any \(x_i\) changes \(f\) and preserves \(h\). The case
\(q=n\) is symmetric.

Suppose \(p,q<n\). Give the first reader a prescribed symbol \(a\)
and run its tree on the whole product with uniform measure, including
inputs for which \(h\ne a\). Complete any branch impossible under \(h=a\) with an arbitrary
answer within depth \(p\), as we may also do for the second tree
at depth \(q\).

Identify each nonempty leaf with the set of inputs reaching it.
Since the path fixes only the slots it reads, some \(x_i\) remains
free. The guess is therefore correct on exactly \(1/K\) of the leaf.
The success set for \(a\) has measure \(1/K\) and contains
\(\{h=a\}\). Summing over all \(a\) gives total measure one on
both sides, so every inclusion is an equality. The same count applies to the second reader. Either
reader answers correctly with \(a\) exactly when \(h=a\).

Now prescribe \(a\) to the first reader and \(b\) to the second.
Two leaves are \emph{compatible} if some input reaches both.
If their paths both missed slot \(i\), we could vary \(x_i,y_i\)
independently without changing either guess. For \(a\ne b\) we
could make both guesses right, and for \(a=b\) just the first.
Either outcome contradicts the success criterion. Compatible
paths must therefore cover every slot, giving \(p+q\ge n\).

Assume \(p+q=n\). Compatible leaves now read complementary sets.
We claim that every leaf of one reader is compatible with every
leaf of the other. Fix a leaf \(L\) of the first tree and prescribe
\emph{any} symbol \(b\) to the second reader. Each leaf \(M\) of
this second tree that meets \(L\) fixes only slots left free by \(L\).
Under the product measure, conditioning on \(L\) therefore preserves
the probability of \(M\). Hence
\[
  1=\sum_{M\cap L\ne\varnothing}\Pr(M\mid L)
   =\sum_{M\cap L\ne\varnothing}\Pr(M).
\]
Every leaf has positive probability. Thus for every \(b\), all leaves
of the second tree meet \(L\) and read precisely the slots missed
by \(L\). Fix one of those leaves and interchange the readers.
For every \(a\), the first reader must inspect exactly the slots of \(L\).
\end{proof}

At a feasible cut \(B\) the two depths are consequently
\(|B^c|\) and \(|B|\). To describe the records in \(\Rec_B\)
we need a label for \(x_B\) that works for every choice of the
visible letters \(x_{B^c}\).

Fix the same base inputs \(x^0,y^0\) throughout. For \(f\), the \emph{isolated section}
on \(S\subseteq[n]\) is \(f_S(x_S)=f(x_S,x^0_{S^c})\), constant
when \(S\) is empty. We call \(S\) a
\emph{block} of \(f\) if changing the exterior preserves the partition
of the settings on \(S\). In other words, for all \(u,v\) on \(S\)
and all \(z\) on \(S^c\),
\[
             f(u,z)=f(v,z)\quad\Longleftrightarrow\quad f_S(u)=f_S(v).
\]
For nonempty \(S\), both \(f_S\) and \(f(\,\cdot\,,z)\) take all
\(K\) values. Thus the block condition says precisely that
\(f(u,z)=\rho_z(f_S(u))\) for a permutation \(\rho_z\).
This is the usual factorization of a \emph{multiary quasigroup}
(a reversible function). The outer map \((a,z)\mapsto\rho_z(a)\)
is reversible since \(f_S\) is onto and \(f\) is reversible.
Use the same conventions for \(g\). We abbreviate the values
\(f_S(x_S),g_S(y_S)\) to \(X_S,Y_S\). At cut \(B\) the two hidden
labels form the pair
\[
             P_B=(X_B,Y_{B^c}).
\]

\Needspace{8\baselineskip}
\begin{theorem}[Optimal records]\label{cuts:exact}
Each optimal record belongs to a unique feasible cut, and
\[
   \Cuts=\{B\subseteq[n]\mid B\text{ is a block of }f
                    \text{ and }B^c\text{ is a block of }g\}.
\]
At each nonempty proper feasible cut the records are precisely
\(h=M(P_B)\), where
\(M\) is a Latin square, bijective in each of its two arguments.
At \(\varnothing\) the only record class is \(g\), and at \([n]\)
it is \(f\).
\end{theorem}

\begin{proof}
Lemma~\ref{records:division} gives the cut and settles the endpoints.
At an interior cut, once the first reader's view of \(B^c\) is fixed,
varying \(x_B\) forces the reader to give all \(K\) answers from
\(K\) symbols. Its decoder is a permutation. Since the view and \(f\)
now determine \(h\), the record ignores \(y_B\). The second reader
similarly shows that \(h\) ignores \(x_{B^c}\).

Hold \(y_{B^c}\) fixed. For each choice of \(x_{B^c}\) the first
decoder shows that \(f\) and \(h\) induce the same partition of the
settings on \(B\). Since \(h\) ignores \(x_{B^c}\), this partition
is independent of the exterior. Thus \(B\) is a block of \(f\).
Exchanging the readers gives the block \(B^c\) of \(g\). These two
partition identities say that \(h\) depends only on \(P_B\) and is
bijective in each label separately.

Conversely, given the two blocks, the first reader knows the second
label and can invert \(M\) to obtain the first. The block condition
then gives \(f\). Likewise the second reader recovers \(g\).
Addition modulo \(K\) supplies a Latin square for every \(K\).

In each slot the record is bijective in one letter and ignores
the other. This holds even at the endpoints. The slots where it
uses \(x_i\) are precisely those in \(B\), proving uniqueness.
\end{proof}

Once the two labels are given, this is the familiar Latin square
condition for two-way relaying~\cite[\S III]{relay}. Here the
decoding requirement also forces the labels themselves.

\section{The two conversion costs}\label{sec:prices}

Choose \(h\in\Rec_B\) and \(h'\in\Rec_C\).
To see how much extra work the one-symbol restriction can impose,
compare the cost of recovering \(h'\) from \(h\) with that of
recovering \(P_C\) from \(P_B\). Put
\[
 I=B\cap C,\qquad U=B\setminus C,\qquad V=C\setminus B,\qquad
 J=B^c\cap C^c.
\]
The records use different letters on the \emph{changed slots}
\(U\cup V\) (Figure~\ref{fig:record-slots}). Write
\[
                \delta=|U|+|V|,\qquad \ell=\min(|I|,|J|).
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,
    dot/.style={circle,inner sep=0pt,minimum size=4.6pt,open mark},
    used/.style={dot,fill=black}]
  \node[anchor=east] at (-12,0) {Source \(h\) or \(P_B\)};
  \node[anchor=east] at (-12,-10) {Target \(h'\) or \(P_C\)};
  \foreach \pos/\partname/\src/\dest/\foot in {
    0/I/-5/-5/{\(f_I(x_I)\)},
    26/U/-5/5/{vary \(y_i\)},
    52/V/5/-5/{vary \(x_i\)},
    78/J/5/5/{\(g_J(y_J)\)}}{
    \begin{scope}[shift={(\pos,0)}]
      \node at (0,15) {\(i\in\partname\)};
      \draw[guide] (-9,11.5) -- (9,11.5);
      \node at (-5,7) {\(x_i\)};
      \node at (5,7) {\(y_i\)};
      \draw[emphasis] (\src,0) -- (\dest,-10);
      \foreach \a in {-5,5} {
        \node[dot] at (\a,0) {};
        \node[dot] at (\a,-10) {};
      }
      \node[used] at (\src,0) {};
      \node[used] at (\dest,-10) {};
      \node at (0,-17) {\foot};
    \end{scope}
  }
\end{tikzpicture}
\caption{A solid mark shows which letter affects the value.
An open circle marks the letter it ignores. A read reveals both.
Varying \(y_i\) in \(U\) or \(x_i\) in \(V\) changes the target
alone, so each of these slots must be read.}\label{fig:record-slots}
\end{figure}

Fix the letters in all changed slots. What remains unknown on the
common sides \(I,J\) enters both pairs through the same two labels
\[
                       r=f_I(x_I),\qquad s=g_J(y_J).
\]
For \(I\ne\varnothing\), evaluate \(f_B\) using the block \(C\).
The letters on \(V\) are at base, so the label of \(C\) is \(r\).
Outside \(C\) we have \(x_U\) and base letters on \(J\), so \(f_B\)
is a known permutation of \(r\), as is \(f_C\) by symmetry.
If \(I=\varnothing\), the changed slots already give \(f_B,f_C\).
The same argument for \(g\) shows that either pair determines
\((r,s)\), which in turn determines both pairs.

When \(I,J\) are nonempty, \(h\) and \(h'\) are now Latin squares on
the same \(K\times K\) array of pairs \((r,s)\). The stored symbol
specifies \(K\) cells, one in each row and column. One unread slot
in \(I\) still allows any row, and one in \(J\) still allows any
column. If the target varies among those \(K\) cells, the reader
must therefore exhaust one common side.

\begin{theorem}[Conversion at arbitrary cuts]\label{transfer:price}
For the full pairs of labels,
\[
                  \cost{P_C}{P_B}=\cost{P_B}{P_C}=\delta.
\]
Single records also cost \(\delta\) in either direction if \(\ell=0\).
For \(\ell>0\), compare the partitions of the array into symbol
classes given by the two Latin squares. Then
\[
  \cost{h'}{h}=\cost{h}{h'}=
  \begin{cases}
    \delta & \text{if the partitions agree at every setting of \(U\cup V\)},\\
    \delta+\ell & \text{if they differ at some setting}.
  \end{cases}
\]
At the same cut, distinct record classes cost \(\ell\) to convert.
\end{theorem}

\begin{proof}
The reader must inspect every changed slot on every input. Skipping one would allow
the change in Figure~\ref{fig:record-slots} to alter the target
without affecting the source or any reply. The reader would follow
the same path and return the same value. These \(\delta\) reads
suffice for the full pairs by passing from \(P_B\) to \((r,s)\)
and then to \(P_C\).

If exactly one common side is empty, each record is bijective in the
surviving label by Theorem~\ref{cuts:exact}. If both are empty, we
have read the whole input.

For \(\ell>0\), agreement of the partitions lets us rename the
source symbol by a permutation that may depend on the letters just
read. Even if the partitions differ, reading the smaller common side
as well gives one of \(r,s\). The source square gives the other, so
we can evaluate the target.

To see why the extra reads are necessary, fix a setting of
\(U\cup V\) where the partitions differ.
Since both have \(K\) classes, neither refines the other. Two cells
therefore have the same source symbol and different target symbols.
On any input realizing the first cell at this setting, the reader
must exhaust \(I\) or \(J\). Indeed, if it left \(i\in I\) and
\(j\in J\) unread, reversibility would let us realize the second
cell by changing \(x_i\) and \(y_j\) alone. The source symbol and
every reply would stay fixed, forcing the same answer on both inputs.
This path also reads every changed slot, so it costs at least
\(\delta+\ell\).
The argument works in either direction. For \(B=C\) there are no
changed slots, so agreement means precisely equality up to a fixed
renaming.
\end{proof}

\section{Overlapping blocks}\label{sec:overlap}

Changing the letters on \(U\cup V\) permutes the rows and columns
of the two Latin squares in Theorem~\ref{transfer:price}.
For crossing cuts, the row labels come from the overlapping blocks
\(B,C\) of \(f\). Their three parts, in order, are \(U,I,V\).
The column labels come from \(B^c,C^c\) in \(g\), with parts
\(V,J,U\). The middle parts give exactly the labels \(r,s\).

Two blocks \emph{overlap} if they meet and neither contains the
other. Ordering the arguments by first difference, intersection,
second difference and exterior gives the group factorization
of Belousov~\cite[Theorem~2.1, case~\(\mathrm{II}_2\), p.~36]{belousov1972}.
Cheremushkin~\cite[2.4, p.~98]{chere} writes the product for
arbitrary sets of variables and specifies uniqueness up to isomorphism.
See also Zaslavsky~\cite[Corollary~9.5(c), author version]{zaslavsky2012}.
To compare different overlaps we use the isolated sections themselves
as labels.

\begin{lemma}[Overlap]\label{cuts:overlap}
Let \(L,M,R\) be disjoint and nonempty, with \(L\cup M\) and \(M\cup R\)
blocks of \(f\). Then \(L,M,R\) and \(L\cup M\cup R\) are blocks.
There is a group law \(*\) on the output alphabet, with the base
output as identity, such that
\[
 f(u,v,w,z)=\rho_z\bigl(f_L(u)*f_M(v)*f_R(w)\bigr),
 \qquad \rho_0=\mathrm{id},
\]
where \(u,v,w\) are the inputs on \(L,M,R\), \(z\) is the exterior
and each \(\rho_z\) is a permutation.
\end{lemma}

\begin{proof}
Write \(0\) for a base tuple or the base output. The three labels
\(a=f_L(u),\ b=f_M(v),\ c=f_R(w)\) vary independently. At middle input \(0\) we may replace \(u\) by any setting
with label \(a\), using the block \(L\cup M\), and similarly
for \(w\) using \(M\cup R\). Thus \(f(u,0,w,z)=F_z(a,c)\).
Varying one letter at either end proves bijectivity in each argument.
Define \(a*c=F_0(a,c)\). Its identity is \(0\).

We can now move the middle label to either end. For each label
\(t\) choose \(u_t,w_t\) with \(f_L(u_t)=f_R(w_t)=t\).
Since \(f_{M\cup R}(v,0)=b=f_{M\cup R}(0,w_b)\), we have
\[
 f_{L\cup M}(u,v)=f(u,0,w_b,0)=a*b.
\]
Moving \(b\) to the left gives \(f_{M\cup R}(v,w)=b*c\).
In every exterior we can therefore replace \((u,v)\) by
\((u_{a*b},0)\) or \((v,w)\) by \((0,w_{b*c})\). The two choices give
\[
 F_z(a*b,c)=f(u,v,w,z)=F_z(a,b*c).
\]
Taking \(z=0\) gives associativity, and bijective translations
give inverses. Taking \(a=0\) yields \(F_z(b,c)=F_z(0,b*c)\).
Thus \(\rho_z(t)=F_z(0,t)\) gives the required factorization.
The union is a block, and cancellation shows that each of the
three parts is a block as well.
\end{proof}

\section{When the changed slots suffice}\label{sec:transfer}

At a crossing the moving letters can translate the source on the
left and the target on the right. A conversion using only those
letters requires invariance under both actions.

A partition of \(G\times H\) is \emph{Latin} if each part meets
each row and each column exactly once. A translation preserves
the partition if it permutes the parts.

\begin{lemma}\label{transfer:graph}
A Latin partition of a product of groups \(G\times H\) is invariant
under all left translations if and only if its parts are the left
cosets of the graph of an isomorphism \(\phi:G\to H\).
The partition determines \(\phi\) uniquely. In abelian groups
written additively, the cosets are the fibers of
\((r,s)\mapsto s-\phi(r)\).
\end{lemma}

\begin{proof}
Assume left invariance and let \(D\) be the part containing the
identity. Translating by \(p^{-1}\) shows that \(p,q\) lie in the
same part if and only if \(p^{-1}q\in D\). Thus \(D\) is a subgroup
by closure under left quotients, and the part through \(p\) is \(pD\).
The projections of \(D\)
are bijective by the Latin condition. Composing the inverse of the
first with the second gives the unique isomorphism with graph \(D\),
the bijective case of Goursat's lemma~\cite[Theorem~2.1 and proof]{bauer}.
Conversely, the cosets project bijectively onto each factor and left
translations permute them.

In the abelian case the coset through \((r,s)\) meets row
zero at \((0,s-\phi(r))\).
\end{proof}

For example, in a translation-invariant Latin partition on four
letters the part through \((0,0)\) must be a subgroup of order
four. Figure~\ref{transfer:collision} shows why changing the second
group can destroy this possibility.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=9mm,y=-6.4mm,
  step arrow/.style={-{Stealth[length=1.8mm,width=1.35mm]},
                     emphasis,shorten <=3.3pt,shorten >=3.6pt}]
  \foreach \shiftx in {0,7}{
    \begin{scope}[shift={(\shiftx,0)}]
      \foreach \i in {0,1,2,3}{
        \node at (-.68,\i) {\(\i\)};
        \foreach \j in {0,1,2,3}
          \fill (\i,\j) circle[radius=.82pt];
      }
    \end{scope}
  }
  \foreach \i/\r in {0/0,1/a,2/b,3/c}{
    \node at (\i,-.82) {\(\i\)};
    \node at ({7+\i},-.82) {\(\r\)};
  }
  \foreach \x/\y in {0/0,1/1,2/2,3/3,7/0,8/1,7/2,8/3}
    \fill (\x,\y) circle[radius=2.6pt];
  \foreach \i in {0,1,2}
    \draw[step arrow] (\i,\i) -- ++(1,1);
  \draw[step arrow] (7,0) -- (8,1);
  \draw[step arrow] (8,1) -- (7,2);
  \draw[step arrow] (7,2) -- (8,3);
  \node at (1.5,4.12) {\(+(1,1)\) in \(\Z/4\times\Z/4\)};
  \node at (8.5,4.12) {\(+(1,a)\) in \(\Z/4\times\F_2^2\)};
\end{tikzpicture}
\caption{The class of \((0,0)\) must meet row \(1\) outside
column \(0\). On the left, \((1,1)\) generates the diagonal.
On the right any nonzero Klein element \(a\) gives \(2(1,a)=(2,0)\),
so the class meets column \(0\) twice.}%
\label{transfer:collision}
\end{figure}

\Needspace{10\baselineskip}
\begin{proposition}[One crossing]\label{transfer:crossing}
Let \(B,C\) be crossing feasible cuts of any sizes. Let \(G,H\)
be the laws in Lemma~\ref{cuts:overlap} for \(U,I,V\) in \(f\)
and \(V,J,U\) in \(g\). If both are abelian, define
\[
        h_S^\phi=Y_{S^c}-\phi(X_S)
             \quad(\phi\in\Iso(G,H),\ S=B,C).
\]
The pairs costing \(\delta\) are precisely
\((h_B^\phi,h_C^\phi)\), with no repetition in either coordinate.
If either group is nonabelian there are no such pairs.
All remaining pairs cost \(\delta+\ell\).
\end{proposition}

\begin{proof}
In multiplicative notation the overlap lemma gives
\[
 P_B=(X_U r,Y_V s),\qquad P_C=(r X_V,s Y_U),
 \qquad (r,s)=(X_I,Y_J).
\]
The four multipliers vary independently by reversibility and the
full product assumption. Set them all to the identity. The pair
\((r,s)\) ranges over every cell, so by Theorem~\ref{transfer:price}
cost \(\delta\) requires a common partition. This determines both
rules up to renaming.

Varying \(X_U,Y_V\) forces left invariance of this partition,
and varying \(X_V,Y_U\) forces right invariance. Together they
suffice, since both translated partitions then equal the original.

By Lemma~\ref{transfer:graph} the identity class is the graph of an
isomorphism \(\phi\). Conjugations preserve the partition and fix
the identity, so the graph is normal. Conjugating \((r,\phi(r))\)
by \((z,1)\) gives \(\phi(zrz^{-1})=\phi(r)\). Injectivity forces
commutativity in the first group, hence also in the second.
Conversely, in abelian groups left and right translations agree,
so the cosets of any isomorphism graph give the required partition.
\end{proof}

\begin{lemma}[Propagation]\label{transfer:propagate}
Join feasible cuts by an edge when they cross. In each connected
component with an edge, the law for \(f\) is the same up to reversal
on every edge. The same holds for \(g\).
\end{lemma}

\begin{proof}
Consider edges \(BC,BD\). The cuts \(C,D\) each split \(B\)
into two nonempty parts. Some pair \(i,j\in B\) is separated by
both splits. Otherwise every pair across the first split would
lie on the same side of the second, making the second constant
on \(B\).

Put all letters except \(x_i,x_j\) at base. In the singleton
labels \(X_{\{i\}},X_{\{j\}}\), the section \(X_{\{i,j\}}\) gives
the product for each edge, possibly in reverse order. This follows
by setting the unused factor in Lemma~\ref{cuts:overlap} to the
identity. The same argument on \(B^c\) compares the products for
\(g\). Follow a path to compare any two edges.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Two distinct balanced cuts cross unless complementary. Once an
edge exists, every other feasible balanced cut crosses at least
one of its ends. Hence all such cuts lie in one component.

Choose \(u\in U,\ v\in V\) at one crossing. With all other
letters at base the two sections give \(X_{\{u\}} X_{\{v\}}\)
and \(Y_{\{v\}} Y_{\{u\}}\). The base column and row read off
exactly the singleton labels. Thus using \(u\) for rows in both
tables gives the first law and the opposite of the second.
Inversion identifies a group with its opposite. When the groups
are abelian, even the normalized operations are unchanged by
reversal. Thus when the test succeeds, Lemma~\ref{transfer:propagate}
lets us use the same \(\phi\) at every crossing. The formula for
\(h_B^\phi\) then depends only on \(B\).

Now \(\delta=2a\) and \(\ell=m-a\). Proposition~\ref{transfer:crossing}
gives the claimed costs and matching. Theorem~\ref{transfer:price}
covers complementary and identical cuts.
\end{proof}

\subsection*{The hundred slots}
For the two cyclic sums there are two pairs of cost two, one for
each possible image of a generator. For two bitwise sums there
are six, one for each ordered basis of \(\F_2^2\).
In the mixed case Figure~\ref{transfer:collision} rules out
every two-read conversion. Whatever the rules, some setting of \(u,v\) forces
the reader to exhaust one common side. This costs \(2+49=51\).

One-slot sections at one base can fail to decide the minimum
even given all feasible cuts. Both sums admit every cut and
their one-slot sections at zero coincide.

\subsection*{Choosing the rules in advance}
For balanced cuts we can attain all the minima at once, even
when every pair of rules costs \(m+a\) at a crossing.
For arbitrary cuts a conflict can arise, but it is always local.

\begin{theorem}[Three cuts suffice]\label{transfer:triple}
A family of feasible cuts admits one choice of records attaining
every pair's minimum if and only if every subfamily of at most
three cuts does.
\end{theorem}

\begin{proof}
Join distinct cuts \(B,C\) when \(\ell>0\) and \(c(B,C)=\delta\).
Every other pair attains its minimum for any choice of records
by Theorem~\ref{transfer:price}.

Use the same base at every vertex, so all partitions have the
same axes. Fix an edge. With the changed letters at base,
both label pairs equal \((r,s)=(X_I,Y_J)\) and range over
the full array. Thus we must use the same Latin partition at
both ends. For general settings, Section~\ref{sec:prices} gives
\[
             P_B=(p_U(r),q_V(s)),\qquad
             P_C=(p_V(r),q_U(s)).
\]
The four permutations depend respectively on \(x_U,y_V,x_V,y_U\).
Each is the identity at base. We can vary these four inputs
independently, so each permutation must preserve the partition
while the other square stays fixed.
Conversely, if they all do, the partitions agree for every setting.

Let \(P\) be the group generated by all the row permutations
\(p_U,p_V\) on this edge and \(Q\) the corresponding column group.
Both act transitively. Varying the first letter in a single changed
slot can send any row to any other, and varying the second can
do the same for columns.

The full group of row permutations preserving a Latin partition,
with columns fixed, acts freely. This is the semiregularity of
a component of the left \(A\)-nucleus~\cite[Definition~2.4 and
Theorem~2.38]{shcherbacov}. The column version uses the right
\(A\)-nucleus. To see this directly, fixing one row fixes every part
by its point in that row, then every cell by its column and part.
This bounds the order by \(K\). Since transitivity gives
\(|P|\ge K\), \(P\) is the full row group of every allowed partition.
Likewise \(Q\) is its full column group.

Consequently two incident edges admitting a common partition
have identical row and column groups, hence identical lists of
allowed partitions. The three-cut hypothesis gives this agreement
at every vertex. Choose one partition throughout each component
with an edge and any record at each isolated vertex. The converse
follows by restriction.
\end{proof}

\begin{example}[Two incompatible conversions]\label{transfer:triple-example}
In a finite nonabelian group take
\[
               f=x_1x_2x_3,\qquad g=y_1y_3y_2
\]
with every base letter the identity. The cuts \(\{1\},\{2\},\{1,2\}\)
are feasible since each required block is an interval in its product.
For the two comparisons with \(\{1,2\}\) we obtain
\[
\begin{array}{@{}cccc@{}}
 \toprule
 B&P_B&P_{\{1,2\}}&\text{Translations on both axes}\\
 \midrule
 \{1\}&(x_1,y_3y_2)&(x_1x_2,y_3)&\text{right}\\
 \{2\}&(x_2,y_1y_3)&(x_1x_2,y_3)&\text{left}\\
 \bottomrule
\end{array}
\]
Both minima are one read. Use right cosets of the diagonal
subgroup for the first and left cosets for the second. Yet the
two row groups differ. If every left translation were a right translation,
evaluating at the identity would give the same multiplier, forcing
commutativity. Thus no rule at the larger cut attains both minima.

Conversion between the two singleton cuts always costs two reads
because their intersection is empty. Attaining one of the other minima
forces the remaining cost to be two by Theorem~\ref{transfer:price}.
The minimum total is five. The individual minima sum to four.
\end{example}

\Needspace{20\baselineskip}
\section{Which cuts force addition?}\label{sec:tests}

A cheap exchange can leave some summands hidden. For instance,
in the cyclic example choose two slots \(i,j\) that stay in \(B\).
In \(f\), replace \(x_i+x_j\) by \(\tau(x_i+x_j)\), where
\(\tau\) exchanges 0 and 1. Both cuts still work, and this term
cancels when we update the record. Yet \(f\) has no representation
as an abelian sum of individual letters, as we show below.

\subsection*{The tree of blocks}
The nonempty blocks of a request form a \emph{weakly partitive}
family. They include all singletons and the whole set. For two
overlapping blocks, Lemma~\ref{cuts:overlap} gives the intersection,
both differences and the union. A block is \emph{strong} if no
block overlaps it. The nonempty strong blocks form a tree under
inclusion, with the slots as leaves. The children of each internal
node partition it.

We use the weakly partitive decomposition theorem in the form
given by McConnell and de Montgolfier~\cite[\S2.2, Theorem~2,
author version]{mcconnell}. Each nonsingleton block is a union
of at least two children of its least enclosing node. At a
\emph{complete} node all such unions occur, at a \emph{linear}
node just the consecutive unions in some order, and at a
\emph{prime} node only the whole node occurs.

For quasigroups, Cheremushkin's canonical decomposition already
allows arbitrary permutations of the inputs~\cite[Theorem~1,
Lemma~3, Theorems~2--3 and Assertion~1]{chere}. Consider a product of
at least three factors, each indecomposable for that group law.
Lemma~3 there gives the maximal proper blocks. In the abelian case
one can omit any one factor. In the nonabelian case one must omit
the first or last.
For a fixed order and arity at least three, Zaslavsky characterizes
isotopes of iterated group products by 3-connectivity of the
factorization graph
\cite[Theorem~9.2, author version]{zaslavsky2012}. His Example~9.2
uses diameters for an operation of arity \(2n-1\) arising from
\(n\)-ary associativity. Here the prescribed sets may have no
common interval order, and a cut prescribes different sets for
the two requests.

\begin{lemma}[Sums at a complete node]\label{cuts:coherent}
Suppose a complete node \(A\) of the tree for \(f\) has children
\(A_1,\ldots,A_h\), with \(h\ge3\). There is an abelian group on
the output alphabet, with the base value as zero, such that
\[
 f(x)=\rho_{x_{A^c}}\left(\sum_{j=1}^h X_{A_j}\right),
 \qquad \rho_0=\mathrm{id},
\]
where each \(\rho\) is a permutation. In particular the isolated
section on any union of children is the sum of their labels.
\end{lemma}

\begin{proof}
On three children the overlap lemma gives a product \(a*b*c\)
of their labels. The union of the end children is also a block.
The settings \((a,c)\) and \((a*c,0)\) agree when \(b=0\), hence
\(a*b*c=a*c*b\) for every \(b\). Taking \(a=0\) proves commutativity.
Each isolated pair of children now gives the same law. Triples
sharing a pair agree, and we can pass between any two triples
by replacing one child at a time.

Since every pair of children has a block as its union, replacing
their labels by their sum and zero preserves the answer in every
exterior. Accumulate the total in one child and set the remaining
children to base. This gives the formula at base exterior.
The block property of \(A\) supplies the permutations.
\end{proof}

\subsection*{Prescribed families}
We call \(f\) a \emph{sum} if for fixed bijections \(\lambda_i,\rho\)
and an abelian group of order \(K\) we have
\(f(x)=\rho(\sum_i\lambda_i(x_i))\).
Every subset is then a block. A family \(\mathcal B\) \emph{forces
addition} if both requests must be sums whenever all its cuts are
feasible. Other cuts may also be feasible. The groups may differ.

\Needspace{9\baselineskip}
\begin{theorem}\label{th:force}
Let \(n\ge3,\ K\ge4\). A family \(\mathcal B\) forces addition
if and only if both \(\mathcal A=\mathcal B\) and
\(\mathcal A=\{B^c:B\in\mathcal B\}\) pass these two tests.
\begin{enumerate}
\item Every \(X\subset[n]\) with \(2\le|X|<n\) overlaps some
      member of \(\mathcal A\).
\item If a nonabelian group of order \(K\) exists, no linear
      order makes every member of \(\mathcal A\) an interval.
      We count the empty set as an interval.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{cuts:exact} we can treat the two tables separately,
taking a cyclic sum for the other table in any counterexample.

Suppose the first test fails at \(X\). In \(\Z/K\Z\), let \(\tau\)
interchange 0 and 1 and fix the other letters. Put
\begin{equation}\label{eq:tau}
 F(x)=\tau\left(\sum_{i\in X}x_i\right)+\sum_{i\notin X}x_i .
\end{equation}
This is reversible. Sets within \(X\), containing \(X\) or disjoint
from \(X\) are blocks, since in each case the exterior merely
permutes the partial value. No set \(B\) overlapping \(X\) is a
block. Choose \(i\in B\cap X,\ j\in X\setminus B,\ k\in B\setminus X\).
At zero elsewhere the settings \((x_i,x_k)=(0,0),(1,1)\) give
the same value 1. Setting \(x_j=1\) gives 0 and 3 respectively.
Thus \(F\) admits every prescribed block and fails to be a sum.

If the second test fails, take the ordered product in a nonabelian
group. Every interval is a block. On the first and third positions,
\((1,1)\) and \((a,a^{-1})\) give equal products at identity
exterior. Inserting \(b\) between them separates the outputs
whenever \(ab\ne ba\).

Conversely, the first test leaves only the root and the singletons
as nonempty strong blocks. The root cannot be prime, since a pair
must be overlapped. A complete root gives a sum by
Lemma~\ref{cuts:coherent}. At a linear root the second test implies
that all groups of order \(K\) are abelian. For any nonadjacent
positions, take the interval between them, endpoints included,
and drop opposite ends to form two overlapping intervals.
Lemma~\ref{cuts:overlap} gives an abelian product of the two end
letters in their singleton labels and the middle label, followed
by an exterior permutation. Hence the ends form a block. This
contradicts the interval description.
\end{proof}

\subsection*{Balanced tests}
Give each slot its binary word of membership in the prescribed
cuts. Distinct words are the separating-system condition of
Katona~\cite[\S3]{katona}. Ordinary separation by halves takes
\(\lceil\log_2 n\rceil\) tests~\cite[Theorem~3.1, author version]{halasi}.
Here two words are forbidden.

\begin{corollary}\label{cor:seven}
For \(n=2m\ge6\) and \(K\ge4\), a balanced family forces addition
exactly when its words are distinct and nonconstant, with one
exception. If a nonabelian group of order \(K\) exists, exclude
the family of all \(m+1\) consecutive windows of length \(m\) in
any one order. The minimum size of a forcing family is
\(\lceil\log_2(n+2)\rceil\).
\end{corollary}

\begin{proof}
Equal words leave a pair unoverlapped. A constant word means that
on one side all tests avoid that slot, leaving its complement
unoverlapped.

Conversely, suppose the words are distinct and nonconstant. If
no test overlaps a proper \(X\) of size at least two, a test
separating two members of \(X\) must lie strictly inside \(X\).
Thus \(|X|>m\). Every test now meets \(X\), so every test must
lie inside it. This leaves some word constantly zero. Complementing
all the words proves the same assertion for the second table.

If all tests are intervals, covering the two ends requires
windows starting at 1 and \(m+1\). For \(1\le i<m\), separating
\(i,i+1\) requires the window starting at \(i+1\). These exhaust
the possibilities. The complements are windows after exchanging
the two halves of the order, so one exception covers both tables.

There are \(2^q-2\) nonconstant words of length \(q\). For
\(q=\lceil\log_2(n+2)\rceil\), choose \(m\) distinct complementary
pairs of them. Each test is balanced, and \(2m+2\le2^m\) for
\(m\ge3\) gives \(q\le m\), ruling out the window exception.
\end{proof}

\Needspace{5\baselineskip}
On a hundred slots take the seven-bit expansions of \(1,\ldots,50\)
and their bitwise complements. Each bit selects fifty slots.
If these seven cuts work, every cut works. Six bits give only
62 nonconstant words. Even seven successful tests leave the
conversion price open for \(K=4\), as the two sums in
Section~\ref{sec:intro} show.

\Needspace{6\baselineskip}
\begin{corollary}[Sharp thresholds for addition]\label{cor:thresholds}
Let \(n=2m\ge6,\ K\ge4\). More than half of all balanced cuts,
or more than \(2^{n-1}+2\) cuts of arbitrary sizes, force addition.
At exactly half, the only nonforcing balanced families consist
of all halves containing a given slot or all halves avoiding it.
\end{corollary}

\begin{proof}
A constant word permits half the balanced cuts. Equal words permit
only the fraction \((m-1)/(2m-1)\), and the \(m+1\) windows are
fewer than half since \(\binom{2m}{m}\ge\binom{2m}{2}>2(m+1)\).
Thus equality requires the full family allowed by one constant word.

Among all cuts, a set \(X\) of size \(k\) missed by the overlap test
permits exactly
\begin{equation}\label{eq:miss}
             2^k+2^{n-k+1}-2
\end{equation}
subsets, supersets and disjoint sets together. This convex expression
is largest at \(k=2,n-1\), and one interval order allows only
\(1+n(n+1)/2<2^{n-1}+2\) sets. Both bounds are attained by
\eqref{eq:tau} with \(|X|=n-1\) and a cyclic sum for the other
table. Exchanging the tables complements the family.
\end{proof}

\section{How many summands can be recovered?}\label{sec:sharp-inverse}

For \(n=2m\ge6\), more than \(3\cdot2^m-2\) feasible cuts of
arbitrary sizes guarantee two feasible balanced cuts differing by one
exchange. At equality there may be only two complementary halves.
The count also controls the number of slots that can fail to
appear as individual summands.

Put \(s=\lceil n/2\rceil,\ N=|\Cuts|,\ d=n-\log_2 N\).
Call a family of cuts a \emph{cube} if it is nonempty and specified
by equalities and fixed values of membership bits.

\begin{theorem}[Sharp exception bound]\label{core:sharp}
Let \(n\ge6\) and suppose
\begin{equation}\label{eq:dense}
             N>2^{s+1}+2^{n-s}-2 .
\end{equation}
Then \(N\ge 2^{s+2}\). There is a cube \(\mathcal D\subseteq\Cuts\)
with \(2^{n-\lceil d\rceil}\) members and at most \(2^{n-s}-4\)
feasible cuts outside it. The slots whose bits can vary independently
of all others in the cube form the unique largest set \(T\) on which both
requests are abelian sums.
More precisely, with \(E=T^c\),
\[
 |E|\le2\lceil d\rceil,\qquad
 f(x)=\rho_{x_E}\left(\sum_{i\in T}X_{\{i\}}\right),\qquad
 g(y)=\sigma_{y_E}\left(\sum_{i\in T}Y_{\{i\}}\right).
\]
The output permutations may depend on the exceptional letters.
The two group types are determined by the requests. The cuts alone
determine \(T\) by
\[
 i\in T\quad\Longleftrightarrow\quad
 |\{B\in\Cuts:B\triangle\{i\}\in\Cuts\}|>N/2.
\]
\end{theorem}

Condition~\eqref{eq:dense} holds eventually when \(d=o(n)\).
The coefficient two is sharp even in this range.
We first locate one large complete node in each tree, then compare
the two partitions into children.

\begin{lemma}\label{core:node}
A tree of blocks on \(n\ge6\) slots with more than
\(2^{s+1}+2^{n-s}-2\) blocks, including the empty set, has a complete
node with \(h\ge s+2\) children. At most \(2^{n-h+1}-2\) blocks
are outside the cube of unions of those children.
\end{lemma}

\begin{proof}
Give a node with \(r+1\) children weight \(r\). The internal
weights sum to \(n-1\) by counting edges. Besides the empty set
and \(n\) singletons, count each block at its least enclosing
node. A complete node contributes \(b(r)=2^{r+1}-r-2\), a linear
node \(l(r)=r(r+1)/2\), and a prime node 1. These count the
allowed unions of at least two children, including the node itself.

Suppose every complete node has weight at most \(s\).
If all weights are at most \(s\), the total contribution is at most
\(b(s)+b(n-1-s)\). Indeed \(l(r)\le b(r)\), and \(b(0)=0\)
with increasing successive differences. Shifting weight from
the smaller of two positive weights to the larger until one is
zero or the other reaches \(s\) can only increase the bound.
Adding \(n+1\) gives \(2^{s+1}+2^{n-s}-2\).

Otherwise a noncomplete node has weight \(r>s\). The contribution
is at most \(l(r)+b(n-1-r)\), convex on \([s,n-1]\).
At \(s\) the preceding bound applies. At \(n-1\) we use
\[
 1+n(n+1)/2\le 2^{s+1}+2^{n-s}-2.
\]
This holds at \(n=6,7\), and increasing \(n\) by two more than
doubles the right side and less than doubles the left.

Thus a complete node with \(h\ge s+2\) children exists. The other
nodes have total weight \(n-h\), so at most
\[
       n+1+b(h-1)+b(n-h)-2^h
          =2^{n-h+1}-2
\]
blocks remain after removing its \(2^h\) child unions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{core:sharp}]
Each table has at least \(N\) blocks. Choose the nodes given by
Lemma~\ref{core:node}. Let \(\mathcal D\) consist of cuts \(B\)
that are unions of children at the first node and whose complements
are unions of children at the second. All are feasible. We lose at
most \(2(2^{n-s-1}-2)=2^{n-s}-4\) feasible cuts, so
\(|\mathcal D|>2^{s+1}\).

Join slots in a common child of either node. The bits
\(b_i=\mathbf 1_{\{i\in B\}}\)
must be constant on each connected component, fixed to zero
outside the first node and to one outside the second. These are
all the constraints, and consistency follows from nonemptiness.
With \(q\) free components, \(|\mathcal D|=2^q\). Hence
\[
 q\ge s+2,\qquad 2^q\le N\le 2^q+2^{n-s}-4<2^{q+1},
 \qquad q=n-\lceil d\rceil.
\]

\begin{samepage}
\Needspace{11\baselineskip}
The brackets below show seven slots of a larger example. All
other slots are free singleton children in both trees. The first node omits \(7\), so \(b_7=0\). The second ties
\(6\) to \(7\).
\[
\begin{tikzpicture}[x=11mm,y=1.18mm,line width=.60pt,inner sep=0pt]
  \foreach \i/\pos/\val in {1/0/\alpha,2/1/\alpha,3/2/\alpha,
                            4/3.55/\beta,5/4.55/\beta,6/6.1/0,7/7.1/0}{
    \coordinate (p\i) at (\pos,0);
    \node at (p\i) {\(\i\)};
    \node at (\pos,-9) {\(\val\)};
  }
  \node at (-1.15,4.2) {\(f\)};
  \node at (-1.15,0) {\(i\)};
  \node at (-1.15,-4.2) {\(g\)};
  \node at (-1.15,-9) {\(b_i\)};
  \foreach \i/\j in {1/2,3/3,4/5,6/6}
    \draw ([xshift=-3mm,yshift=2.8mm]p\i) -- ++(0,1.8)
       -| ([xshift=3mm,yshift=2.8mm]p\j);
  \foreach \i/\j in {1/1,2/3,4/4,5/5,6/7}
    \draw ([xshift=-3mm,yshift=-2.8mm]p\i) -- ++(0,-1.8)
       -| ([xshift=3mm,yshift=-2.8mm]p\j);
\end{tikzpicture}
\]
Here \(\alpha,\beta\) are free. Taking \((\alpha,\beta)=(1,0)\)
gives \(B\cap[7]=\{1,2,3\}\).
\par
\end{samepage}

The \(t\) free singleton components form \(T\). They are precisely
the slots that are singleton children at both nodes. Each of the
other \(q-t\) free components uses at least two slots, so
\(t\ge2q-n\ge4\). This gives the exception bound. By
Lemma~\ref{cuts:coherent} the children at each node contribute
additively. Holding the other children fixed simply translates
the sum before the exterior permutation. This gives both formulas.

To see maximality, write \(p\) for the number of fixed slots and
\(w_j\) for the sizes of the free nonsingleton components. Then
\begin{equation}\label{eq:slack}
 p+\sum_j(w_j-2)=n-2q+t\le t-4.
\end{equation}
Any abelian sum with fixed input bijections and an exterior
permutation makes every pair of summand slots a block.
If one summand lies outside a chosen node, all the summands
must lie outside it. Otherwise the pair would overlap
that strong node. If a summand slot belongs to a nonsingleton child,
all summand slots must lie in that child by the same argument.
Thus any competing common set meeting \(E\) lies among the fixed
slots or in a single free component. Both are smaller than \(T\)
by~\eqref{eq:slack}.

Any two slots in \(T\) recover each group in the normalized labels.
Indeed, in any sum representation let \(z\) be the sum at base
and \(\pi\) the output permutation there. The map
\(a\mapsto\pi^{-1}(a)-z\) sends singleton values to increments
and pair values to their sum. This also proves independence of
the base up to isomorphism.

Finally, flipping a slot of \(T\) preserves the cube, which
contains a strict majority of the feasible cuts. For any other slot every feasible flip pair has at least
one end outside the cube. Thus at most \(2(2^{n-s}-4)<N/2\) cuts
allow that flip.
\end{proof}

\begin{example}[Sharpness]\label{core:pairs}
On four letters write \(x_i=(u_i,v_i)\in\F_2^2\). Choose a matching
\(M\) of \(b=o(n)\) pairs of positions and set
\[
 f(x)=\left(\sum_i u_i,\ \sum_i v_i+
                   \sum_{\{i,j\}\in M}u_i u_j\right),
 \qquad g(y)=\sum_i y_i\quad\text{in }\F_2^2 .
\]
We can solve for \(u_i\) and then \(v_i\), so \(f\) is reversible.
Every set is a block of \(g\). A union of whole pairs and unpaired
positions is a block of \(f\), since no product straddles the cut.

Suppose \(B\) contains \(i,k\) but omits the mate \(j\) of \(i\).
Starting at zero, flip \(u_i,u_k\). This preserves both bits of
\(f\), since \(i,k\) are not mates. Setting \(u_j=1\) separates the
two settings by adding \(u_i\) to the second bit. Thus \(B\) fails
the block test.

Each whole pair costs one bit of choice. The \(2b\) singletons at
paired positions are the only extra cuts, giving
\[
 |\Cuts|=2^{n-b}+2b,\qquad
 d=b-\log_2(1+2b/2^{n-b}).
\]
Since \(2b<2^{n-b}\) eventually, \(\lceil d\rceil=b\).
Any sum with fixed input relabellings on at least three positions
makes every pair among them a block. If one position were paired, taking it with any
position other than its mate would violate the block test. The
\(n-2b\) unpaired positions themselves give a sum in both tables,
with the remaining letters acting by translation.
\end{example}

\subsection*{Conversion within the cube}
Every feasible cut splitting \(T\) belongs to \(\mathcal D\).
Indeed, a block containing one slot of \(T\) and missing another
meets the chosen node without containing it. By strength it lies
inside that node. Since it contains a singleton child, it is a union
of children. Apply this argument to \(B\) in the first tree and
\(B^c\) in the second. Thus there are also at most \(2^{|E|+1}\)
feasible cuts outside the cube.

Within the cube, even nested cuts can be compared in the same
two groups. An entire component can move as a summand although
none of its slots can move separately.

\begin{proposition}\label{transfer:all}
For distinct \(B,C\in\mathcal D\) with \(\ell>0\), the pairs
of cost \(\delta\) are precisely
\[
 (h_B^\phi,h_C^\phi),\qquad h_S^\phi=Y_{S^c}-\phi(X_S),
 \qquad \phi\in\Iso(G,H),
\]
where \(G,H\) are the groups of Theorem~\ref{core:sharp}.
They form a matching. Each \(\phi\) works simultaneously on
the whole cube.
\end{proposition}

\begin{proof}
Intersections and differences of child unions are child unions.
In particular, \(U=B\setminus C=C^c\setminus B^c\) and \(V\)
are unions in both trees. Lemma~\ref{cuts:coherent} gives
\[
 P_B=(X_I+X_U,Y_J+Y_V),\qquad P_C=(X_I+X_V,Y_J+Y_U).
\]
Thus \(h_C^\phi-h_B^\phi=Y_U-Y_V+\phi(X_U-X_V)\), determined
by the changed slots. This also works when \(\ell=0\).

For necessity put all changed letters at base. Since \(I,J\)
are nonempty, the labels run over the full product. Cost \(\delta\)
requires a common partition by Theorem~\ref{transfer:price}.
Choose \(k\in U\), interchanging the cuts if necessary.
Varying \(x_k\) translates just the source rows, and varying
\(y_k\) translates just the target columns. Each gives every
translation by reversibility. Lemma~\ref{transfer:graph} now
recovers a unique isomorphism from either partition.
\end{proof}

\Needspace{16\baselineskip}
\begin{corollary}[Sharp threshold for an exchange]\label{transfer:balanced}
Let \(n=2m\ge6\). If \(N>3\cdot2^m-2\), every feasible balanced
cut belongs to \(\mathcal D\), and a feasible single exchange
exists. The minimum cost between distinct feasible balanced cuts
is 2 for isomorphic groups and \(m+1\) otherwise. Over all pairs of
distinct balanced record classes, allowing the cut to stay the
same, the minima are 2 and \(m\), respectively.
For \(K\ge4\) the count threshold is sharp.
\end{corollary}

\begin{proof}
In either tree the chosen node has at least \(m+2\) children.
Its exterior has at most \(m-2\) slots and each child at most
\(m-1\). A block of size \(m\) must therefore be inside the node
and a union of children, by strength. Apply this to both halves.

Start with the slots fixed to one. Each of the \(q\ge m+2\)
free components contains a slot, so at most \(m-2\) slots are fixed. While the size is below \(m-t+1\), add a free nonsingleton
component.
This is possible since taking all of them would give at least
\(2m-(m-2)-t=m-t+2\) slots.
Each step adds at most \(t-2\) by~\eqref{eq:slack}, so the size
stays below \(m\). Fill to \(m\) from \(T\). At least one slot in \(T\) lies on each side, giving the exchange.

In fact every single exchange moves two slots of \(T\), since
a nonsingleton component can only move as a whole in one direction.
Thus the normalized tables of
Theorem~\ref{thm:main} give these same groups. The minima for distinct
cuts follow by taking \(a=1\).
At one cut different classes cost \(m\). For nonisomorphic groups
\(K\ge3\), so two classes exist. Swap two rows of any Latin square.
An untouched row forces any identifying output permutation to be
the identity, which cannot undo the swap.

At equality use~\eqref{eq:tau} with \(|X|=m\) and take \(g\)
cyclic. By~\eqref{eq:miss} there are \(3\cdot2^m-2\) feasible
cuts. Only \(X,X^c\) are balanced.
\end{proof}

\medskip
\noindent AI models were used in the development of this paper.
\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}